\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{xcolor}

\definecolor{ink}{HTML}{174E65}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Exact Simulation of Harmonic Exit Laws: Stopping-Time Exponents and Sample-Size Moments},pdfauthor={Etsuo Kato}}
\title{\color{ink}Exact Simulation of Harmonic Exit Laws\\[4pt]\large Stopping-Time Exponents and Sample-Size Moments}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract} How many Cauchy observations are needed to sample exactly from harmonic measure near a filled exponential fixed point? On a patch of scale $\delta$, the best uniform exponential tail rate has order $\delta^2$, while the minimax moment of the sample count for every real order $r>0$ has order $\delta^{\kappa-2r}$. The multiplier at the fixed point determines $\kappa$. A single sampler starts observing with probability of order $\delta^\kappa$. Every sampler with this start probability must sometimes use at least a constant times $\delta^{-2}$ observations. Given a start, the probability of exceeding this threshold is bounded away from zero at some parameter. The construction uses a general simulation lemma for densities analytic in several coin biases, with tail exponent at least a constant times the squared analytic radius. A truncated likelihood difference bound gives the matching moment estimates.

\end{abstract}


\section{The experiment and its costs}\label{sec1}

Fix an exponential base $B>e^{1/e}$ and put $\lambda=\log B$. Let $L$ be the upper fixed point of $G(z)=\operatorname{Log}(z)/\lambda$ for the principal logarithm. Set
\[
\mu=\operatorname{Log}(\lambda L),\qquad
\alpha=2\pi i/\mu=\kappa+i\omega.
\]
Let $V$ be a compact subset of the open cone $\{v\in\mathbb C:\Re v>0,\ \Re(\bar L v)<0\}$. Assume $\operatorname{int}V\ne\varnothing$. Write $K_\delta=L+\delta V$. For small $\delta>0$ this patch lies inside the cell of Section~\ref{sec2}. Let $\Psi$ be the disk coordinate of its filled quotient, normalized by sending the filled point to zero. With $\sigma$ normalized arc length on the unit circle $\mathbb T$, our input and target laws are
\[
\begin{aligned}
 C_z(dx)&=\frac{\Im z}{\pi|x-z|^2}\,dx\quad(x\in\mathbb R),\\
 Q_z(du)&=P_z(u)\sigma(du),\quad P_z(u)=\frac{1-|\Psi(z)|^2}{|u-\Psi(z)|^2}.
\end{aligned}
\]
An algorithm knows the parameter set $K$ but not $z\in K$. It may use a free independent random seed and sequential i.i.d. observations from $C_z$. It stops almost surely at a nonnegative integer $\tau$ and returns a circle point $U$ with law $Q_z$ for every $z\in K$. Only observations are charged. Exact real arithmetic and arbitrary measurable kernels are allowed. Define
\[
\begin{gathered}
 M_r(K)=\inf_{\mathcal A}\sup_{z\in K}\mathbb E_z\tau^r,\qquad
 R(K)=\inf_{\mathcal A}\sup_{z\in K}\mathbb P_z(\tau\ge1),\\
 S(K)=\sup_{\mathcal A}\liminf_{n\to\infty}
 \frac{-\log\big(\sup_{z\in K}\mathbb P_z(\tau>n)\big)}{n}.
\end{gathered}
\]
All extrema range over exact algorithms, with $-\log 0=+\infty$.

\begin{theorem}\label{main} As $\delta\downarrow0$,
\[
 S(K_\delta)\asymp\delta^2,\qquad R(K_\delta)\asymp\delta^\kappa,\qquad
 M_r(K_\delta)\asymp_r\delta^{\kappa-2r}\quad(0<r<\infty).
\]
Constants depend only on $B,V$ and, for moments, $r$. One construction attains all the stated orders. Moreover, for every fixed $A_0>0$ there are $\varepsilon,c>0$ depending only on $B,V,A_0$ such that every exact algorithm with start probability at most $A_0\delta^\kappa$ satisfies
\[
 \sup_{z\in K_\delta}\mathbb P_z(\tau>\varepsilon\delta^{-2})\ge c\delta^\kappa
\]
for $0<\delta<\delta_0$, where $\delta_0$ depends only on $B,V,A_0$ and is uniform over algorithms. The start decision uses only the seed, so its probability is independent of $z$.
\end{theorem}

\textbf{Related work.} Keane and O'Brien \cite{ko} formulated the Bernoulli factory problem. Nacu and Peres \cite{np} related fast simulation to analyticity. Holtz, Nazarov and Peres \cite{hnp} studied smoothness and approximation rates. Paes Leme and Schneider \cite{ps} considered several input coins, and Morina et al. \cite{dice} treated transformations between finite dice via perfect sampling. Taylor \cite{taylor} characterizes uniform power-law tail bounds for the number of rolls needed to generate a binary output in terms of polynomial approximation, including the case of several input dice. Lemma~\ref{analytic} adapts the compatibility condition of Nacu and Peres \cite{np} to subdensities on a general output space. Under its positivity and analyticity assumptions, it gives an exponential tail bound with rate at least $c\rho^2$ for analytic radius $\rho$.

Long \cite{tail} studies the optimal exponential tail for deterministic one-coin factories through complex continuation and stopping-word constraints. Long \cite{moment} characterizes randomized moment budgets for binary outputs by finite tests. Here a complex slice of the Cauchy likelihood detects a branch point, and finite differences of a stopped experiment give matching costs for a shrinking family of circle laws. We use neither characterization in the proofs. The quotient geometry and harmonic measure come from \cite{abel} and \cite{bayes}. The question here is the cost of sampling that measure from observations.

\section{From the quotient to a local power}\label{sec2}

Write $L=a+id$, $\theta=\lambda d\in(0,\pi)$ and $m=\lambda L$. Since $e^{\lambda L}=L$ and $\arg L=\theta$,
\[
 m=\theta\cot\theta+i\theta,\qquad
 \lambda=\frac{\theta}{\sin\theta}e^{-\theta\cot\theta},\qquad
 \mu=\log(\theta/\sin\theta)+i\theta.
\]
Indeed $\theta\,d\log\lambda/d\theta=(1-\theta\cot\theta)^2+\theta^2>0$, and the limiting values of $\lambda$ are $1/e$ and infinity. This proves uniqueness and gives $\kappa=2\pi\theta/|\mu|^2>0$ and $\omega=2\pi\log(\theta/\sin\theta)/|\mu|^2>0$.

Let $D=\{z\in\mathbb H:\Re z>a,\ |z|<|L|\}$. In the closure identify $a+it$ with $e^{\lambda(a+it)}$ for $0\le t<d$, removing $L$ before filling the end. Thus $D$ is the interior of the upper cell denoted by $Q_b$ in \cite{bayes} with $b=B$. We use the filled disk construction of \cite[Sections~2–3]{abel}. For $B=e$, \cite[Lemma~7.3]{bayes} describes the filling and \cite[proof of Theorem~7.4]{bayes} gives the Poisson density at an interior point. The variable-base construction appears in \cite[Section~7.3]{bayes}, where Theorem~7.6 identifies the limiting phase law at the filled point. For every base here we define the interior law directly by the disk Poisson kernel in Section~\ref{sec1}. A rotation of the disk merely rotates all outputs.

In the linearizing coordinate $\chi(L)=0$, $\chi'(L)=1$, $\chi(Gz)=\chi(z)/m$, the lifted logarithm changes by $-\mu$ under the edge identification in the direction of $G$. Thus $\xi=\log\chi/\mu$ changes by $-1$. The filling chart of \cite{abel} is $\exp(2\pi i\xi)=\chi^\alpha$. Passing from this chart to the normalized disk coordinate gives, on the chosen sector,
\begin{equation}\label{eq1}
 \Psi(z)=\Phi(\chi(z)^\alpha),\qquad \Phi(0)=0,\qquad \Phi'(0)=A\ne0.
\end{equation}
Here $\Phi$ is a local biholomorphism. On a fixed small neighborhood of $V$ inside the cone, $\chi(L+\delta v)=\delta v(1+O(\delta))$. Expanding both factors gives uniformly
\begin{equation}\label{eq2}
 \Psi(L+\delta v)=A\delta^\alpha v^\alpha+
 O(\delta^{\kappa+\min(1,\kappa)}).
\end{equation}
We take $\log\delta$ real and use the sector branch for $v^\alpha$. The Poisson formula yields $\mathbb E_z U=\Psi(z)$. Thus the first circle moment retains the branch singularity even as the laws converge uniformly in density to $\sigma$.

\section{Sampling an analytic family of densities}

\begin{lemma}\label{analytic} Let $J\subset(0,1)^\ell$ be compact. Each independent round supplies $\ell$ independent Bernoulli variables of means $p_1,\ldots,p_\ell$. Use the maximum norm. On the real $2\rho$-neighborhood of $J$ in the closed cube, $0<\rho\le1$, let $f(p,u)$ be jointly measurable probability densities relative to a probability $\nu$ on a standard Borel space. Assume $f\ge b>0$ and that around every point of this neighborhood $f(\cdot,u)$ extends holomorphically to the polydisk of radius $\rho$, with modulus bounded by $M$ uniformly in $u$. Then one sampler returns exactly $f(p,u)\nu(du)$ for each $p\in J$, with round count $T$ satisfying
\[
 \sup_{p\in J}\mathbb P_p(T>n)\le C e^{-cn\rho^2}.
\]
The constants depend only on $\ell,b,M$, independently of $J,\rho$.
\end{lemma}

\begin{proof} At stage $n$ put $N=n\rho^2$. Start at $n_0=\lceil N_0/\rho^2\rceil$ and double successively. We first construct approximate densities indexed by empirical frequencies, then subtract enough mass to make successive emissions consistent.

\textbf{Bernstein coefficients.} For a polynomial of degree at most $n$ in each variable let $\mathcal B_{n,x}$ extract its tensor Bernstein coefficient at the grid point $x$ of denominator $n$. For coordinate $i$ form a list $X_{i,1},\ldots,X_{i,n}$ of $nx_i$ ones and the remaining zeros. The Bernstein coefficient at $x$ of the polynomial $(p_i-s)^j$ is the average product of $j$ distinct list entries shifted by $-s$, by conditioning independent observations on their count. For $s\in[0,1]$ and $1\le j\le n$,
\begin{equation}\label{eq3}
 |\mathcal B_{n,x}(p_i-s)^j|\le [e^{3/2}(|x_i-s|+\sqrt{j/n})]^j.
\end{equation}
Indeed the coefficient of $t^j$ in $\prod_{k=1}^n(1+t(X_{i,k}-s))$ is $\binom nj$ times this average. On $|t|=a_0$ the product is bounded by $\exp(na_0|x_i-s|+na_0^2/2)$ since $|1+w|\le e^{\Re w+|w|^2/2}$. Take $a_0=(j/n)/(|x_i-s|+\sqrt{j/n})$ and use Cauchy's estimate and $\binom nj\ge(n/j)^j$. Coefficients multiply across coordinates.

Let $\mathcal H_n$ average over the frequencies $Y$ in random halves of the $\ell$ lists at frequencies $x$, independently across coordinates (each list has length $2n$). Conditioning twice gives $\mathcal H_n\mathcal B_{n,\cdot}P=\mathcal B_{2n,x}P$. Hoeffding's inequality for sampling without replacement \cite[Section~6]{hoeff} gives
\[
 \mathbb P(\|Y-x\|>s)\le2\ell e^{-2ns^2},\qquad n\mathbb E\|Y-x\|^2\le C_\ell .
\]

\textbf{Approximation.} Fix $t_0=1/8$. Choose $\eta>0$ sufficiently small as specified below, then choose $N_0$ last. Set $k_n=\lfloor\eta N\rfloor$. Since $\eta\rho^2\le1$, we have $k_n\le n$, as required for coefficient extraction and degree elevation. Let $T_{x,k}$ be the Taylor polynomial of $f(\cdot,u)$ at $x$ through total degree $k$. Suppress $u$ in estimates. For $d_J(x)=\operatorname{dist}(x,J)<2\rho$, the coefficient $\mathcal B_{n,x}T_{x,k_n}$ integrates to one. Indeed the integrated analytic function equals one on a real open subset near the center, hence all positive degree coefficients integrate to zero, also at cube faces by continuity. Taylor coefficients are measurable by real difference quotients. Linear terms vanish under centered extraction. By \eqref{eq3}, the terms of degree $j\ge2$ contribute at most
\[
 M\binom{j+\ell-1}{\ell-1}(e^{3/2}\sqrt{j/N})^j .
\]
Extracting a factor $j/N$ and summing gives $O(N^{-1})$ when $4e^{3/2}\sqrt{\eta}<1$.

Blend this coefficient with $1$ using weight $\min(1,(2-d_J(x)/\rho)_+)$ on the coefficient, taking $1$ alone outside. Call the result $g_n(x,u)$. It is at least $b/2$ for large $N_0$ and within $O(N^{-1})$ of the same blend of $f$ and $1$. That blend is $C/\rho$-Lipschitz by Cauchy estimates on each part of a line segment inside the neighborhood and continuity at the cutoff. Consequently
\begin{equation}\label{eq4}
 |\mathcal H_n g_n-g_{2n}|\le C N^{-1/2}.
\end{equation}

\textbf{Interior estimate.} Suppose $d_J(x)\le\rho/2$. When $\|Y-x\|\le t_0\rho$, the radius $\rho/4$ polydisk at $Y$ lies within radius $3\rho/8$ of $x$. The local extensions agree on this smaller polydisk by uniqueness on their real overlap. The remainder $f-T_{x,k_n}$ is $O(e^{-c k_n})$ there by the geometric Taylor bound. Its degree $k_n$ Taylor polynomial at $Y$ is $T_{Y,k_n}-T_{x,k_n}$. Applying the preceding centered estimate with radius $\rho/4$ bounds its extracted coefficient by $Ce^{-c k_n}$. Since $d_J(Y)\le d_J(x)+\|Y-x\|\le5\rho/8<\rho$, the weight in $g_n(Y,u)$ is one.

On the shells $2^{q_0} t_0\rho<\|Y-x\|\le2^{q_0+1}t_0\rho$, $q_0\ge0$, \eqref{eq3} and the Taylor bounds at $x$ give
\[
 |\mathcal B_{n,Y}T_{x,k_n}|\le CM(k_n+1)^\ell[C(1+2^{q_0} t_0)]^{k_n}.
\]
The shell probability is at most $2\ell\exp(-2N4^{q_0}t_0^2)$. Decrease $\eta$ so that $\eta\log[C(1+2^{q_0} t_0)]\le4^{q_0}t_0^2/2$ for all $q_0$ (the ratio of the logarithm to $4^{q_0}$ is bounded). Since $g_n$ is bounded, the total shell error is exponentially small in $N$. Elevate $T_{x,k_n}$ exactly and use the centered geometric bound at $2n$ for degrees $k_n+1$ through $k_{2n}$. Hence for some $c_0>0$,
\begin{equation}\label{eq5}
 |\mathcal H_n g_n-g_{2n}|\le Ce^{-c_0N}\qquad(d_J(x)\le\rho/2).
\end{equation}

\textbf{Consistency and sampling.} Define
\[
 D_J(x)=(\rho/2-d_J(x))_+,\qquad b_n(x)=N^{-1/4}\exp(-\gamma nD_J(x)^2).
\]
Since $D_J$ is 1-Lipschitz, Jensen's inequality and $(a_1+a_2)^2\le3a_1^2/2+3a_2^2$ imply
\[
 \mathcal H_n b_n\ge N^{-1/4}\exp(-3\gamma nD_J(x)^2/2-3\gamma C_\ell).
\]
Choose $\gamma>0$ with $e^{-3\gamma C_\ell}>2^{-1/4}$ and $3\gamma/8<c_0$. The difference $\mathcal H_n b_n-b_{2n}$ is at least a positive constant times $N^{-1/4}\exp(-3\gamma nD_J(x)^2/2)$. Outside the interior this dominates \eqref{eq4}, and inside it dominates \eqref{eq5} since $nD_J^2\le N/4$. Taking $N_0$ large now ensures $h_n=g_n-b_n\ge0$ and $h_{2n}\ge\mathcal H_n h_n$.

Imagine all future observations generated even on stopped paths. At $n_0$ emit the sublaw $h_{n_0}\nu$ and continue with the residual probability. Given the $2n$ totals, the previous cumulative output sublaw is $(\mathcal H_n h_n)\nu$ by the conditional half-sample law. Indeed, given the prefix counts, emissions through $n$ are independent of subsequent observations. On surviving paths emit
\[
 \frac{h_{2n}-\mathcal H_n h_n}{\mathcal H_n b_n}\,\nu,
\]
of mass $1-b_{2n}/(\mathcal H_n b_n)\in[0,1]$, using fresh randomness. This restores the induction at $2n$, including independence of future observations.

For $p\in J$ the empirical frequencies lie within $\rho/4$ of $p$ except with probability at most $2\ell e^{-N/8}$. There $D_J\ge\rho/4$, so the expected residual mass is at most $Ce^{-cN}$. The expected $g_n$ converge uniformly in $u$ to $f(p,u)$ by the Lipschitz estimate and concentration. The cumulative sublaws therefore converge to the required law. Between successive stages the last stage is at least half the elapsed count, and increasing $C$ covers counts below $n_0$. \end{proof}

\section{Upper bounds by sampling on a rare event}

Use independent observations at thresholds $t_1=0,t_2=1$. Writing $z=x+iy$, put $p_j=\mathbb P_z(X<t_j)$ and
\[
 \beta_j=\tan(\pi(p_j-1/2))=(t_j-x)/y,\qquad
 y=\frac{t_2-t_1}{\beta_2-\beta_1},\qquad x=t_1-\beta_1 y.
\]
This inverse extends holomorphically near the probability pair at $L$ with bounded derivatives there. Let $J$ be the image of $K_\delta$ in probability coordinates. Complexify $x,y$ and put $z^*=x-iy$, $\Psi^*(w)=\overline{\Psi(\bar w)}$. The real Poisson density has extension given by
\[
 P_z(u)-1=\frac{\Psi(z)\bar u}{1-\Psi(z)\bar u}
          +\frac{\Psi^*(z^*)u}{1-\Psi^*(z^*)u}.
\]
For $\rho=c_1\delta$ with sufficiently small fixed $c_1$, the radius $\rho$ polydisks about the real $2\rho$-neighborhood of $J$ move $z$ and $\overline{z^*}$ by at most $O(c_1\delta)$ from the patch. Both stay in the region of \eqref{eq2}. Thus $|P_z(u)-1|\le C_1\delta^\kappa$ there.

With probability $1-q$, where $q=2C_1\delta^\kappa<1$, return a uniform point immediately. Otherwise apply Lemma~\ref{analytic} to $1+(P_z-1)/q$ relative to $\sigma$. This density integrates to one on the real neighborhood, is at least $1/2$ there and is bounded in modulus by $3/2$ on the polydisks. Mixing gives exactly $Q_z$. Two observations per round give
\begin{equation}\label{eq6}
 \sup_{K_\delta}\mathbb P_z(\tau>n)\le Cq e^{-cn\delta^2}\quad(n\ge0).
\end{equation}
This proves the upper bound for $R$ and lower bound for $S$. For every $r>0$, integrate $rt^{r-1}\mathbb P_z(\tau>t)$ over $t>0$, using \eqref{eq6} at $\lfloor t\rfloor$. Substitution of $s=t\delta^2$ gives $\mathbb E_z\tau^r\le C_r q\delta^{-2r}$.

\section{Necessary costs of exact simulation}\label{sec5}

\subsection{Truncation and finite differences}

Wolfowitz \cite{wolf} developed a sequential Cramér–Rao inequality. For a fast, possibly randomized Bernoulli factory with differentiable target $f$ taking values in $(0,1)$ on an open subset of $(0,1)$, Mendo \cite{mendo} uses this approach to bound the expected input count below by $p(1-p)f'(p)^2/[f(p)(1-f(p))]$. Our Cauchy experiment admits a finite-difference bound of arbitrary integer order. Truncation allows us to assume only almost sure stopping and to treat fractional moments.

Write $\Delta_h U_0(z)=U_0(z+h\mathbf e)-U_0(z)$ for a fixed unit direction $\mathbf e$ in the plane. In the next lemma all suprema are over the segment $I=\{z+t\mathbf e:0\le t\le jh\}$.

\begin{lemma}\label{difference} Let $I$ lie in a fixed compact $F\subset\mathbb H$. Suppose the same algorithm stops almost surely throughout $I$ and returns a possibly complex statistic $W$ with $|W|\le1$. Put $U_0(z)=\mathbb E_z W$. For any integer $j\ge1$, $h>0$ and integer $m_0\ge1$,
\begin{equation}\label{eq7}
 |\Delta_h^j U_0(z)|\le C_{j,F}h^j\sup_I\mathbb E(\tau\wedge m_0)^{j/2}
              +2^j\sup_I\mathbb P(\tau>m_0).
\end{equation}
In particular, if $0<h\le1$ and $0<r\le j/2$, then
\begin{equation}\label{eq8}
 |\Delta_h^j U_0(z)|\le C_{j,r,F}h^{2r}\sup_I\mathbb E\tau^r.
\end{equation}
\end{lemma}

\begin{proof} Split at $m_0$. The binomial formula gives the last term of \eqref{eq7} for the late part. The zero-sample contribution is constant. For $1\le n\le m_0$ integrate $W\mathbf1_{\{\tau=n\}}$ against the seed law and the product density $\Pi_n$ of the first $n$ observations. The integrand apart from $\Pi_n$ is parameter independent. The formula for $C_z$ bounds all directional log-density derivatives through order $j$ uniformly in the observation on a compact neighborhood of $F$. For fixed $n$, differentiation under the integral follows from domination by a constant times $\prod_{k\le n}(1+x_k^2)^{-1}$.

At the current parameter let $S_n=\partial_{\mathbf e}\log \Pi_n$. It is a martingale with bounded increments, centered by differentiation of the one-sample normalization. In $\partial_{\mathbf e}^j\Pi_n/\Pi_n$ a term with $a_1$ first derivatives and $a_2$ higher derivatives of $\log \Pi_n$ is bounded by $C|S_n|^{a_1}n^{a_2}$, where $a_1+2a_2\le j$. Hence the ratio in modulus is at most $C(|S_n|^j+n^{j/2})$. Summing over the disjoint stopping events bounds the absolute derivative of the early part by
\[
 C\left(\mathbb E|S_{\tau\wedge m_0}|^j+
 \mathbb E(\tau\wedge m_0)^{j/2}\right)
 \le C'\mathbb E(\tau\wedge m_0)^{j/2}.
\]
The discrete Burkholder–Davis–Gundy inequality \cite{bdg} applies also at $j=1$, since the stopped quadratic variation is bounded by $C(\tau\wedge m_0)$ and the independent seed preserves the martingale property. Integrating the derivative at $z+(t_1+\cdots+t_j)\mathbf e$ over $[0,h]^j$ proves \eqref{eq7}.

Take $m_0=\lfloor h^{-2}\rfloor$. Then $[h^2(\tau\wedge m_0)]^{j/2}\le(h^2\tau)^r$, and $\tau>m_0$ implies $\tau>h^{-2}$ by integrality. Markov's inequality proves \eqref{eq8}. \end{proof}

\subsection{Moments and the probability of starting}

Take $\mathbf e=1$ in the complex plane. For any $j\ge1$ choose a short horizontal segment in $\operatorname{int}V$ starting at $v_*$ with step $h_0>0$ and length $jh_0$. The derivative $\alpha(\alpha-1)\cdots(\alpha-j+1)v_*^{\alpha-j}$ is nonzero because $\omega>0$. The normalized difference tends to this derivative as $h_0\downarrow0$, so fix a step with nonzero difference. Equation \eqref{eq2} gives
\begin{equation}\label{eq9}
 |\Delta_{\delta h_0}^j\Psi(L+\delta v_*)|\ge c_j\delta^\kappa.
\end{equation}
The factor $\delta^{i\omega}$ has modulus one. Apply \eqref{eq8} with $W=U$ and $j=\lceil2r\rceil$ to get the lower bound for $M_r$. For $j=1$ the contribution on $\{\tau=0\}$ cancels because it is independent of $z$, leaving at most $2\mathbb P(\tau\ge1)$, which proves the lower bound for $R$.

Now suppose $\mathbb P(\tau\ge1)\le A_0\delta^\kappa$. In \eqref{eq7} take $j=1$ and $m_0=\lfloor\varepsilon\delta^{-2}\rfloor$. The first term is at most $Ch_0\sqrt{\varepsilon}A_0\delta^\kappa$ because the truncated count vanishes unless sampling starts. Choose $\varepsilon$ so that this is at most half of \eqref{eq9}. The second term gives the asserted tail lower bound. Dividing by the start probability shows that, for some parameter, the conditional probability of exceeding this scale is bounded below uniformly in $\delta$.

\textbf{Why a second difference matters for the mean.} For the two endpoints $z,w$ of the first-order test, the input relative entropy has order $\delta^2$ and the output relative entropy has order $\delta^{2\kappa}$. Indeed disk automorphisms reduce each pair of Poisson laws to the uniform law and a pole of modulus $t$, with divergence $-\log(1-t^2)$ by averaging the log density. The two moduli are $|z-w|/|z-\bar w|$ and $|\Psi(z)-\Psi(w)|/|1-\overline{\Psi(w)}\Psi(z)|$, respectively. For finite mean, summing the bounded one-step log-likelihood ratios up to stopping gives transcript divergence $\mathbb E_z\tau\,\mathrm{KL}(C_z\Vert C_w)$ by conditioning on survival before each step. Data processing therefore gives only a bound of order $\delta^{2\kappa-2}$ from this pair. Taking $j=2$ in \eqref{eq8} retains the first power of the output variation and yields $\delta^{\kappa-2}$.

\subsection{The tail exponent and the branch point}

Fix $v_0\in\operatorname{int}V$ and $w=L+\delta v_0$. Put $\zeta=(z-w)/(z-\bar w)$ and let $z(\zeta)$ denote the inverse. Under $C_w$, $Y=(X-w)/(X-\bar w)$ has law $\sigma$. Under $C_z$ the change of variables gives the Poisson density with pole $\zeta$. Replacing $\bar\zeta$ by an independent variable $\eta_*$ gives
\[
 \mathcal L_{\zeta,\eta_*}(y)=
 \frac{1-\zeta\eta_*}{(1-\zeta\bar y)(1-\eta_* y)},\qquad
 \|\mathcal L_{\zeta,0}\|_{L^2(\sigma)}^2=(1-|\zeta|^2)^{-1},
\]
the last identity following by the geometric series and orthogonality.

Suppose an algorithm has uniform exponent greater than $s>0$. Then $\mathbb P_w(\tau=n)\le C_s e^{-sn}$. Consider
\begin{equation}\label{eq10}
 \sum_{n\ge0}\mathbb E_w\left[
 U\mathbf1_{\{\tau=n\}}\prod_{k=1}^n\mathcal L_{\zeta,\eta_*}(Y_k)\right].
\end{equation}
Each term is holomorphic in the bidisk. By Cauchy–Schwarz and independence it is bounded by $C_s^{1/2}e^{-sn/2}\|\mathcal L_{\zeta,\eta_*}\|_2^n$. Thus \eqref{eq10} converges locally uniformly near $(0,0)$ and on the slice $\eta_*=0$ wherever $-\log(1-|\zeta|^2)<s$. On $\eta_*=\bar\zeta$ near zero, exactness gives $\Psi(z(\zeta))$ because $w$ is interior. The complex linear substitution $(\zeta,\eta_*)=(a_1+ia_2,a_1-ia_2)$ reduces uniqueness to the identity theorem in each variable on a real rectangle. Hence the pure slice continues this germ.

Write $\zeta_L=(L-w)/(L-\bar w)$. If the convergence disk contained $\zeta_L$, its inverse would be a Euclidean disk containing the segment from $w$ to $L$. Along that segment up to $L$, \eqref{eq1} gives the same germ. A sufficiently small circuit around $L$ multiplies $\chi^\alpha$ by $e^{2\pi i\alpha}\ne1$, since $\chi$ has a simple zero. Both values stay in the injectivity neighborhood of $\Phi$ for a small circuit because $\kappa>0$. This contradicts single-valued continuation. Taking the supremum over algorithms yields
\begin{equation}\label{eq11}
 S(K_\delta)\le-\log(1-|\zeta_L|^2),\qquad
 \limsup_{\delta\downarrow0}\delta^{-2}S(K_\delta)
 \le\inf_{v\in\operatorname{int}V}\frac{|v|^2}{4d^2}.
\end{equation}
Indeed $|\zeta_L|=\delta|v_0|/|L-\bar w|$ and $|L-\bar w|\to2d$ for each fixed $v_0$. This completes the proof of Theorem~\ref{main}.

\section{Comparison with fixed-sample approximation}\label{sec6}

The companion paper \cite[Theorem~1.1]{approx} studies the same laws at a fixed sample size. For $n\ge0$ define
\[
 \varepsilon_n(K)=\inf_{\mathcal J}\sup_{z\in K}\|C_z^{\otimes n}\mathcal J-Q_z\|_{\mathrm{TV}},
 \qquad \|P-Q\|_{\mathrm{TV}}=\sup_E|P(E)-Q(E)|,
\]
where $\mathcal J$ ranges over randomized kernels from $\mathbb R^n$ to $\mathbb T$. This is the one-sided Le Cam deficiency from the sample experiment to the exit experiment in the normalization of \cite{approx}. Couple an exact algorithm to its truncation by using the same seed and observations. At time $n$ return a predetermined point of the circle if the algorithm has not stopped. The outputs can differ only on $\{\tau>n\}$, so
\[
 \varepsilon_n(K)\le\sup_{z\in K}\mathbb P_z(\tau>n),\qquad
 S(K)\le\liminf_{n\to\infty}-n^{-1}\log\varepsilon_n(K).
\]
The construction in \eqref{eq6} thus recovers the fixed-sample upper bound $C\delta^\kappa e^{-cn\delta^2}$ for every $n\ge1$ and extends it to $n=0$. In the other direction, \cite[Theorem~1.1]{approx} gives
\[
 \varepsilon_n(K_\delta)\ge c\delta^{\kappa_1}e^{-Cn\delta^2}
 \qquad(n\ge1,\ 0<\delta\le\delta_1),
\]
where $\kappa_1>\kappa$ and $c,C,\delta_1>0$ depend only on $B,V$. Holding $\delta$ fixed as $n\to\infty$ gives $S(K_\delta)\le C\delta^2$. The proof of Theorem~\ref{main} in Sections~\ref{sec2}--\ref{sec5} is independent of \cite{approx} and gives the explicit upper constant in \eqref{eq11}.

\textbf{What a single cutoff can prove.} For a fixed $r>0$ define
\[
 H_r(\delta)=\sup_{n\ge1}n^r\varepsilon_n(K_\delta).
\]
For every exact algorithm and each $n$, Markov's inequality bounds $n^r\varepsilon_n(K_\delta)$ by $\sup_{z\in K_\delta}\mathbb E_z\tau^r$. Hence $H_r(\delta)\le M_r(K_\delta)$. For each fixed $0<\iota<2$ and all sufficiently small $\delta$, \cite[Theorem~6.1]{approx} gives $\varepsilon_n(K_\delta)\ge c_\iota\delta^\kappa$ uniformly for $1\le n\le\delta^{-2+\iota}$. Choosing $n=\lfloor\delta^{-2+\iota}\rfloor$ yields
\[
 H_r(\delta)\ge c_{r,\iota}\delta^{\kappa-2r+\iota r}.
\]
The exponent loss can be made arbitrarily small, but the constant depends on $\iota$. The next result quantifies the loss after optimization.

\begin{proposition}\label{cutoff} Fix $r>0$ and put $\ell_\delta=\log(1/\delta)$. There are constants $0<a_r<A_r$ depending only on $B,V,r$ such that for all sufficiently small $\delta$,
\begin{equation}\label{eq12}
 e^{-A_r\sqrt{\ell_\delta}}
 \le \frac{H_r(\delta)}{\delta^{\kappa-2r}}
 \le e^{-a_r\sqrt{\ell_\delta}}.
\end{equation}
\end{proposition}

\begin{proof} Set $t=n\delta^2$. Define
\[
 \Xi_\delta(t)=
 \begin{cases}
 \displaystyle\frac{\ell_\delta}{1+\log(\ell_\delta/t)},&0<t\le\ell_\delta,\\[2mm]
 t,&t>\ell_\delta .
 \end{cases}
\]
Multiplying the uniform budget bound of \cite[Theorem~6.1]{approx} by $t^r/\delta^\kappa$ gives, for every integer $n\ge1$ and all sufficiently small $\delta$,
\[
 c\,t^r e^{-C\Xi_\delta(t)}
 \le \frac{n^r\varepsilon_n(K_\delta)}{\delta^{\kappa-2r}}
 \le C\,t^r e^{-c\Xi_\delta(t)}.
\]
Here $c,C>0$ depend only on $B,V$. Set $b_\delta=\exp(-\sqrt{\ell_\delta})$. For the lower bound take $n=\lfloor b_\delta/\delta^2\rfloor$. Since $b_\delta/\delta^2\to\infty$, we have $b_\delta/2\le t\le b_\delta$ for small $\delta$. Thus $\Xi_\delta(t)\le\sqrt{\ell_\delta}$ and the normalized value is at least $c\,2^{-r}e^{-(r+C)\sqrt{\ell_\delta}}$.

For the upper bound, if $t\le b_\delta$ then $t^r\le e^{-r\sqrt{\ell_\delta}}$. If $b_\delta<t\le \ell_\delta$, then
\[
 \Xi_\delta(t)\ge\frac{\ell_\delta}{1+\log \ell_\delta+\sqrt{\ell_\delta}}\ge\tfrac12\sqrt{\ell_\delta}
\]
for large $\ell_\delta$. The factor $t^r\le \ell_\delta^r$ costs only $r\log \ell_\delta=o(\sqrt{\ell_\delta})$ in the exponent. Finally, for $t>\ell_\delta$ we have $t^re^{-ct}\le e^{-ct/2}$ once $\ell_\delta$ is large enough. Taking the supremum and absorbing fixed factors into the exponents proves \eqref{eq12}. \end{proof}

By Theorem~\ref{main}, the ratio $H_r(\delta)/M_r(K_\delta)$ therefore tends to zero faster than any negative power of $\log(1/\delta)$ and more slowly than any positive power of $\delta$. This comparison concerns the bound from a single cutoff. Integrating the worst-case tail need not give a lower bound on the worst-case moment because the maximizing parameter may vary with the cutoff.

The gap is also visible at the scale of the long runs in Theorem~\ref{main}. Fix $A_0>0$ and take the corresponding constant $\varepsilon>0$ in that theorem. At $n=\lfloor\varepsilon\delta^{-2}\rfloor$, \eqref{eq12} gives $\varepsilon_n(K_\delta)\le n^{-r}H_r(\delta)=o(\delta^\kappa)$, whereas every exact sampler with start probability at most $A_0\delta^\kappa$ has worst-case tail at least $c\delta^\kappa$.

\section{Critical orders and bases}

For a fixed base the critical order is $r_c=\kappa/2$. The minimax moment tends to zero below $r_c$, stays bounded above and away from zero at $r_c$, and diverges above it. Without independent randomness the decision to stop at zero is deterministic. Stopping there always would make the output law constant, contradicting \eqref{eq9}. Thus every such sampler uses at least one observation almost surely. In the randomized model, imposing the same minimum replaces each vanishing order by constant order, since one can take and discard one observation on the immediate-output branch.

Now let the base vary. Put $g(\theta)=\log(\theta/\sin\theta)$. Then
\[
 \kappa=\frac{2\pi}{\theta[1+(g(\theta)/\theta)^2]}.
\]
Since $g(0+)=g'(0+)=0$ and $g''(\theta)=\csc^2\theta-\theta^{-2}>0$, the ratio $g(\theta)/\theta$ increases strictly from zero to infinity. Thus $\kappa$ decreases continuously from infinity to zero as $B$ increases. For every $r>0$ there is exactly one base $B_r$ with $\kappa=2r$. The moment vanishes below that base and diverges above it.

For example, bisection in the monotone equations of Section~\ref{sec2} gives $1.33723<\theta<1.33724$ at $B=e$, so $\kappa\approx4.44695$ and $r_c\approx2.22348$. The first two moments can vanish together while the third must diverge. For the mean, solving $\kappa=2$ gives $2.4304368<\theta<2.4304369$, hence $B_1\approx1.44\times10^{27}$. These numerical values illustrate the exact criteria. Whether equality holds in the second bound of \eqref{eq11} remains open.

\section*{AI assistance}

ChatGPT (GPT-6.3 Astra) was used from the initial research through preparation of the manuscript, including the use of Codex to prepare and check the LaTeX source and PDF. Its contributions included mathematical development, proof construction and verification, literature checks, the optimized cutoff analysis in Section~\ref{sec6}, drafting, revision and typesetting. Anthropic Claude Opus 5.6 provided AI review and formatting checks and proposed the real-order truncation argument, the start-probability and conditional tail bounds, the explicit upper bound in \eqref{eq11}, the relative entropy comparison, the critical-base analysis including the numerical estimate of $B_1$, the coupling by truncation and the quantitative cutoff estimate in Section~\ref{sec6}.


\begin{thebibliography}{99}
\bibitem{bdg} D. L. Burkholder, B. J. Davis and R. F. Gundy. \href{https://doi.org/10.1525/9780520423671-018}{Integral inequalities for convex functions of operators on martingales}. Proc. Sixth Berkeley Symp. Math. Statist. Probab. II (1972), 223–240.
\bibitem{hoeff} W. Hoeffding. \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}. J. Amer. Statist. Assoc. 58 (1963), 13–30.
\bibitem{hnp} O. Holtz, F. Nazarov and Y. Peres. \href{https://doi.org/10.1007/s00365-010-9108-5}{New coins from old, smoothly}. Constr. Approx. 33 (2011), 331–363.
\bibitem{abel} E. Kato. \href{https://hexagonmath.org/2612.06091}{Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence}. Hexagon 2612.06091 (2026).
\bibitem{bayes} E. Kato. \href{https://hexagonmath.org/2612.06807}{A Bayesian characterization of the Cauchy family and the complex logarithm}. Hexagon 2612.06807 (2026).
\bibitem{approx} E. Kato. \href{https://hexagonmath.org/2701.01969}{Exponential approximation of harmonic exit laws from Cauchy samples}. Hexagon 2701.01969 (2027).
\bibitem{ko} M. S. Keane and G. L. O'Brien. \href{https://doi.org/10.1145/175007.175019}{A Bernoulli factory}. ACM Trans. Model. Comput. Simul. 4 (1994), 213–219.
\bibitem{tail} C. D. Long. \href{https://hexagonmath.org/2612.01353v1}{The optimal exponential tail of a deterministic Bernoulli factory}. Hexagon 2612.01353v1 (2026).
\bibitem{moment} C. D. Long. \href{https://hexagonmath.org/2612.01357v1}{Stopping-time moments of Bernoulli factories}. Hexagon 2612.01357v1 (2026).
\bibitem{mendo} L. Mendo. \href{https://doi.org/10.1016/j.spa.2018.11.017}{An asymptotically optimal Bernoulli factory for certain functions that can be expressed as power series}. Stochastic Process. Appl. 129 (2019), 4366–4384.
\bibitem{dice} G. Morina, K. \L atuszy\'nski, P. Nayar and A. Wendland. \href{https://doi.org/10.1214/21-AAP1679}{From the Bernoulli factory to a dice enterprise via perfect sampling of Markov chains}. Ann. Appl. Probab. 32 (2022), 327–359.
\bibitem{np} S. Nacu and Y. Peres. \href{https://doi.org/10.1214/105051604000000549}{Fast simulation of new coins from old}. Ann. Appl. Probab. 15 (2005), 93–115.
\bibitem{ps} R. Paes Leme and J. Schneider. \href{https://doi.org/10.1214/22-AAP1913}{Multiparameter Bernoulli factories}. Ann. Appl. Probab. 33 (2023), 3987–4007.
\bibitem{taylor} J. Taylor. \href{https://arxiv.org/abs/2610.38964v1}{Dice enterprises and polynomial approximation: uniform query tails}. arXiv:2610.38964v1 (2026).
\bibitem{wolf} J. Wolfowitz. \href{https://doi.org/10.1214/aoms/1177730439}{The efficiency of sequential estimates and Wald's equation for sequential processes}. Ann. Math. Statist. 18 (1947), 215–230.
\end{thebibliography}
\end{document}